\documentclass[11pt,letterpaper]{article}
\usepackage[top=0.80in,bottom=0.80in,left=0.95in,right=0.95in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,newtxtext,newtxmath,microtype}
\usepackage{booktabs,tikz,fancyhdr,enumitem,titlesec}
\definecolor{ink}{HTML}{142A42}
\definecolor{teal}{HTML}{006D69}
\definecolor{muted}{HTML}{465E76}
\definecolor{pale}{HTML}{ECF5F3}
\usepackage[colorlinks=true,allcolors=teal,pdftitle={Four GHZ games in three public bits},pdfauthor={Jouni Helminen}]{hyperref}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\large\bfseries\color{teal}}{}{0em}{}
\titlespacing*{\section}{0pt}{6pt}{7pt}
\titlespacing*{\subsection}{0pt}{7pt}{2pt}
\setlist{leftmargin=1.5em,nosep}
\newcounter{thm}
\newcommand{\thmitem}[1]{\refstepcounter{thm}\label{#1}\textbf{Theorem~\thethm.}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\gm}{\operatorname{OR}}
\newcommand{\E}{\mathbb E}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\speaker}[1]{\textcolor{teal}{\textbf{#1}}}
\begin{document}
{\sffamily\color{teal} OBSERVER LIMITS}\par
{\fontsize{26}{30}\selectfont\bfseries\color{ink}Four GHZ games in three public bits\par}
{\large\color{muted}Optimal short codes and the cost of reproducing measured parity tables}\par
\vspace{2pt}
{\normalsize\bfseries\color{ink}Jouni Helminen{\renewcommand{\thefootnote}{\fnsymbol{footnote}}\footnote{The author used AI-assisted mathematical, software, and editorial tools during protocol discovery, verification, and manuscript preparation; all proofs, computational checks, and empirical analyses were independently verified by the author.}}}\enspace{\small\color{muted}Independent Researcher \enspace\textbullet\enspace ORCID: \href{https://orcid.org/0009-0007-2090-9595}{0009-0007-2090-9595}}\par
\vspace{3pt}
\textbf{Abstract.}
Three laboratories receive their parts of several GHZ questions. How much must they tell one another to reproduce the joint answers classically? We construct a simultaneous protocol for four copies with just one public bit per lab. A finite converse gives optimality even for expected length with adaptive speakers and arbitrary stopping. In contrast, any protocol with at most two writers on each path needs one bit per copy for perfect play. A search over the last speaker's possible questions reveals a rigid quadratic structure. The minimum worst-case costs for one through five copies are $1,2,3,3,4$.

A separate inverse calculation starts from two paired tests on IBM Kingston. We recover the exact minimum average communication for each empirical conditional distribution of the two answer parities. The proof combines a lower bound against all interactive protocols with rational mixtures of explicit local simulators. The two dephased controls admit zero-message fits. These are results about a specified information model. The processor does not enforce physical isolation.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily]
\foreach \x/\name/\q in {0/A/{uv+s},5.05/B/{uv+t},10.1/C/{uv+s+t+u+v}}{
  \node[anchor=west,text=ink,font=\sffamily\bfseries] at (\x,1.9){Lab \name};
  \node[anchor=west,text=muted,font=\small] at (\x,1.36){private $(u,v,s,t)_{\name}$};
  \node[anchor=west,fill=pale,minimum width=4.35cm,minimum height=.78cm,text=teal] at (\x,.53){$\q$};
  \draw[teal,thick,->] (\x+2.175,.10)--(\x+2.175,-.39);
}
\fill[ink] (0,-1.20)rectangle(14.45,-.4);
\node[white] at (7.225,-.8){Three public bits \quad $\longrightarrow$ \quad each lab selects its own four-bit answer};
\end{tikzpicture}

\begin{minipage}{.93\linewidth}\small
\textbf{Figure 1.} All three messages can be sent at once. The letters in each expression refer only to that lab's private question. Arithmetic is binary. Section~\ref{sec:certificate} (page~\pageref{sec:certificate}) gives the entire decoder.\end{minipage}
\end{center}

\subsection*{What counts as communication}
For $t$ copies, draw $a,b$ independently and uniformly from $\F^t$ and give $c=a+b$ to the third lab. Each lab receives only its own vector. Their answers $f,g,h\in\F^t$ must satisfy
\[
 f+g+h=\gm(a,b)=a+b+ab ,
\]
where products are coordinatewise. Equivalently the target is half the Hamming weight of each even triple, reduced modulo two \cite{bbt}. Public randomness is independent of the questions. Every paid bit is visible to all. The next writer and the decision to stop are functions only of the public prefix and seed. There is no timing or silence channel. Each answer may depend on the entire transcript and the lab's private input.

\textbf{Scope.} We price communication after the questions arrive. Computation and stored tables are free. A strategy perfect on all inputs also simulates the uniform ideal output law on each allowed parity fiber. Add independent public uniform masks $r,s,r+s$ to the three answers. This does not reproduce general noisy readout distributions. Work on arbitrary local measurement axes \cite{bdg} addresses a broader measurement family. Here the axes are restricted and the number of copies varies.

\newpage
\section{A certificate that fits on a page}\label{sec:certificate}
\thmitem{thm:four-copy} Four parallel games admit an exact simultaneous three-bit protocol. Hence the worst-case cost for $t$ copies is at most $3\lfloor t/4\rfloor+(t\bmod 4)$.

Interpret a four-bit word as the hex digit $u+2v+4s+8t'$ using ordinary integer addition for the encoding. In the following Boolean formulas rename $t'$ as $t$. The three writers send
\[
 m_A=uv+s,\qquad m_B=uv+t,\qquad m_C=uv+s+t+u+v .
\]
First take the transcript $000$. In each row of the table read a digit from the top string and return the digit directly beneath it. Positions refer only to the row's local input, never to another lab's digit.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccc@{}}
\toprule
&\speaker{Lab A}&\speaker{Lab B}&\speaker{Lab C}\\
\midrule
Private question & \texttt{0 1 2 7 8 9 a f} & \texttt{0 1 2 4 5 6 b f} & \texttt{0 5 6 7 9 a b c}\\
Local answer & \texttt{0 0 0 0 0 1 2 7} & \texttt{0 1 2 0 0 0 3 8} & \texttt{0 5 6 7 8 8 8 c}\\
\bottomrule
\end{tabular}
\end{center}
Here is a complete verification of that finite step in pseudocode. Index the three partial maps by their question digits. The loop checks exactly 32 triples.
\begin{quote}\small\ttfamily
for a in domain(A), b in domain(B):\\
\hspace*{1em}c = a XOR b\\
\hspace*{1em}if c in domain(C):\\
\hspace*{2em}assert (A[a] XOR B[b] XOR C[c]) == (a OR b)
\end{quote}

\subsection*{One reduction handles every transcript}
From the public bits form
\[
 \alpha=(0,0,m_A,m_A+m_B+m_C),\qquad \beta=(0,0,0,m_B).
\]
Use the table at $a'=a+\alpha,\ b'=b+\beta,\ c'=c+\alpha+\beta$. The first two bits of each question stay fixed. Substitution gives $000$ for the translated messages and $a'+b'=c'$. To restore the original target use
\[
 \gm(a,b)+\gm(a',b')=
 \underbrace{\alpha+\beta+\alpha\beta+a\beta}_{\text{add at A}}+
 \underbrace{b\alpha}_{\text{add at B}} .
\]
Thus every operation is available locally. Repeat on disjoint blocks and send one raw question bit for each leftover game. \hfill$\square$

\subsection*{A worked instance}
Take $a=\mathtt{9}$, $b=\mathtt{6}$ and $c=\mathtt{f}$. The messages are $001$, giving $\alpha=\mathtt{8}$ and $\beta=0$. The translated questions are $\mathtt{1},\mathtt{6},\mathtt{7}$ and the table answers are $0,0,\mathtt{7}$. Lab A adds $\mathtt{8}$ and lab B adds zero. The XOR is $\mathtt{f}$ as required.

\subsection*{What was discovered}
The search started with a finite table and local information restrictions. It first found truth masks \texttt{033f}, \texttt{566a}, \texttt{6aa9}, with bit $j$ selecting private word $j$. The displayed quadratic code is a simplified construction. Both codes pass direct elimination on the canonical table and on a product of four learned predicates after normalizing the input promise. This product is a mathematical challenge, separate from the paired hardware experiment.

\newpage
\section{Why three writers change the answer}\label{sec:three-writers}
Fix a random seed. A transcript defines a cylinder
\[
 L(A,B,C)=\{(a,b): a\in A,\ b\in B,\ a+b\in C\}.
\]
Indeed each question on the path restricts just one of the three sets. In a perfect protocol the leaf cannot contain a square
\[
 (a,b),\quad(a+d,b),\quad(a,b+d),\quad(a+d,b+d),\qquad d\ne0 .
\]
Each lab sees each of its two local questions twice. Its four outputs sum to zero. The target sum equals $d$ by expansion. We use absence of a square as a necessary condition throughout. For sufficiency we always solve the output equations.

\thmitem{thm:two-writers} If one factor at every nonempty leaf is an affine coset, a perfect protocol needs at least $t$ bits both in expectation and in the worst case. The factor may differ by leaf.

\textit{Proof.} By symmetry suppose $C$ is a coset of $H$. Fix $c\in C$. Two decompositions $a+b=c=a'+b'$ with distinct $a,a'$ from the same $H$-coset would complete a square since $c+a+a'\in C$. Hence there are at most $2^t/|H|$ decompositions per $c$ and $|L|\le2^t$. Under uniform questions no leaf has probability greater than $2^{-t}$. The prefix code has mean length at least the transcript entropy, hence at least $t$. Perfect randomized play is perfect on every input for almost every seed because the input set is finite. \hfill$\square$

This covers every protocol with at most two writers along each path, including adaptive choices of the second writer. It also covers protocols with only affine queries. Sending $a$ in full attains the bound. Thus all three writers and nonlinearity are necessary for the four-copy saving.

\subsection*{Three games and two bits of communication}
Now minimize the expected fraction of wrong coordinates. For a single writer with $M$ messages, the cost is half the optimal mean normalized Hamming distortion of a uniform binary word quantized to $M$ centers. In each message cell and coordinate pair as many opposite sender bits as possible. For each such pair, pair receiver questions differing by the same vector. Each disjoint square costs at least one error in the coordinate. Sending the index of a nearest center and having the receiver take its OR with $b$ attains this bound, since each mismatched bit matters with probability $1/2$.

At $t=3,M=4$, at least four words have distance at least one and four centers can cover those at distance one. The optimum is $1/12$. Allow A and B one bit each. Write $u,v$ for the majority bits of their triples, replicated across coordinates. They can locally assemble the parity
\[
 a+b+ub+va+uv,\qquad
 \text{error}=(a+u)(b+v).
\]
Each residual is independently uniform on the zero word and three unit vectors. The error per coordinate drops to $1/16$.

\textbf{Finite optimality check.} For every $A\times B$, enumerate the two local binary answer tables per coordinate, pinning their first bits to zero by constant shifts. Optimize C by majority on each sum fiber. Independent translations move one member of each set to zero with local corrections as in Section~\ref{sec:certificate}. Minimize over the first split of A. On each child separately the second writer may split A again or split B, with C equivalent to B. The exhaustive totals out of 192 are 16 for one writer, 12 simultaneous and 12 with feedback.

\newpage
\section{What feedback cannot improve}\label{sec:feedback}
\thmitem{thm:exact-costs} The exact zero-error costs under the public model are as follows. A dash means that this analysis does not settle that entry.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Parallel games & 1 & 2 & 3 & 4 & 5\\
\midrule
Worst case & 1 & 2 & 3 & 3 & 4\\
Uniform expected length & 1 & 2 & $11/4$ & 3 & ---\\
\bottomrule
\end{tabular}
\end{center}
The one- and two-copy claims follow from the square obstruction and Theorem~\ref{thm:noisy} (Section~\ref{sec:noisy}). Depth two at three copies and depth two at four copies are impossible by Theorem~\ref{thm:two-writers}. Section~\ref{sec:quadratic} excludes depth three at five copies.

\subsection*{Three copies}
Ask C whether its word is constant. If yes, C sends its value and A answers $a\lor c$. Otherwise A and B send the majority bits of Section~\ref{sec:three-writers}. Coincident nonzero residuals would force $c$ constant, so the latter rule now wins perfectly. The six leaves have sizes $8,8,12,12,12,12$.

The largest square-free cylinder has 12 rows. This small finite bound follows by translating one present triple to zero and testing the $128^3$ triples of subsets containing zero for a square. Therefore six leaves are necessary. At depth $d\le2$, the argument of Theorem~\ref{thm:two-writers} sharpens the size bound to 8. For any terminal of size $s$ these bounds imply
\[
 (7/2-d)s\le48\cdot 2^{-d}.
\]
Sum over the tree and use Kraft's inequality. Since there are 64 rows, mean depth is at least $7/2-48/64=11/4$, attained by the protocol.

\subsection*{Four copies}
The finite upper bound on square-free cylinder size is now 36. For reproducibility, order the factors by size. If the largest has size at most five then the first two give at most 25 rows. Otherwise put the largest $A$ in one of 24 orbits under translations and invertible binary linear maps. Generate these by flipping bits and adding one coordinate into another. Transform all questions consistently to preserve sums. For each $B$ of size at most $|A|$, use the conflict graph $G(A,B)$ of Section~\ref{sec:quadratic}, weighting vertex $c$ by $|A\cap(B+c)|$. A square-free third factor is an independent set. Exact include/exclude recursion, pruned only by the sum of remaining weights, gives maximum 36. The hex masks \texttt{0777}, \texttt{0777}, \texttt{eee0} attain it.

A depth-two node with $m$ rows can stop only for $m\le16$. If it continues, at most 72 rows finish by depth three. Relative to charging three bits to every row, its excess cost is at least
\[
 D(m)=\begin{cases}-m&m\le16,\\ \max(0,m-72)&m>16.\end{cases}
\]
For the depth-one bound $B(m)$ minimize $D(j)+D(m-j)$ over $0\le j\le m$, also allowing $-2m$ when $m\le16$. The root has child sizes $16k,256-16k$. For $k=0,\ldots,8$ the sums of their lower bounds are respectively $112,96,48,48,32,16,8,0,0$. Thus no variable-length strategy beats three bits on average. The construction attains equality. \hfill$\square$

\newpage
\section{How the last speaker reveals a quadratic code}\label{sec:quadratic}
Assume a perfect protocol on four copies has depth at most three. Take the larger first branch, say $|A|\ge8$. A second question from A would leave at most two writers on each remaining path, covering at most $4\cdot16<8\cdot16$ rows. Take the larger branch of the second writer B, giving $|B|\ge8$. The third must be C, since two leaves with at most two writers cannot cover 64 rows.

\subsection*{Turn the unknown final question into a coloring problem}
For each $c$, define $D_c=A\cap(B+c)$, and form the conflict graph $G(A,B)$ on $\F^4$ by putting an edge from $c$ to $c+x+x'$ for distinct $x,x'\in D_c$. These are exactly the two third-lab questions in a forbidden square. Hence C's last message must properly two-color $G(A,B)$.

\textbf{Finite lemma.} For $|A|=|B|=8$, quotient each factor independently by translations. Among $870^2$ ordered representative pairs, 210 give bipartite graphs. In every such pair the graph is connected and both color classes have size eight. The indicators of $A,B$ and either color class are quadratic functions with the same nonzero quadratic part.

\textit{Verification.} The following is the complete enumeration rule. The companion C++ program also checks that each surviving representative yields valid output functions on all eight simultaneous transcripts, by binary elimination with four packed right-hand sides.
\begin{quote}\small\ttfamily
take each weight-eight 16-bit mask least among its 16 translations\\
for A,B in the Cartesian square of this list:\\
\hspace*{1em}build the graph above and skip odd cycles\\
\hspace*{1em}check connectedness and color balance\\
\hspace*{1em}for A, B and the first color class:\\
\hspace*{2em}transform the truth table to multilinear coefficients\\
\hspace*{2em}check degree two and compare the quadratic terms
\end{quote}
Here coefficient $S$ is the XOR of the table on all subsets of $S$. Translating inputs alters only lower-order terms of a quadratic. Independent translations of A and B induce their sum at C. The alternating polar form has rank two in every survivor. On its two-dimensional radical the three linear parts restrict to the three distinct nonzero characters.

\subsection*{Rigidity and the fifth game}
No larger factor can occur on the selected branches. Otherwise choose two eight-subsets $A',A''\subseteq A$ differing by one exchange and fix an eight-subset $B'\subseteq B$ on the opposite side. Because $G(A',B')\subseteq G(A,B)$ whenever $A'\subseteq A$ and $B'\subseteq B$, bipartiteness is inherited by every pair of subsets, so both indicators must be quadratic by the lemma. Their difference has weight two, impossible for a nonzero polynomial of degree at most two in four binary variables. Indeed, summing over the variables of a highest-degree monomial gives odd parity for each fixed assignment of the remaining variables, hence weight at least four. Both first and second splits are therefore balanced. Repeating the argument on each branch proves the last split is balanced as well. The common quadratic part propagates from the root, since complementary indicators differ by a constant.

At five copies restrict the first lab to any affine four-flat $\omega\cdot x=b$ ($\omega\ne0$), the second to a parallel flat and the third to their sum. The square obstruction persists because any nonzero direction $d$ in the parallel linear subspace still produces a nonzero target difference $d$, and Theorem~\ref{thm:two-writers}, the 36-row bound, and the Finite lemma depend solely on square-freeness ($d\ne0$) rather than on coordinatewise $\gm_4$ output equations. Identifying these parallel flats with $\F^4$ by an affine bijection therefore transfers the entire rigidity argument unchanged to every hyperplane, including slanted hyperplanes with $\wt(\omega)\ge2$, forcing the first message to be balanced on every affine hyperplane. Its sign function then has zero sum and zero correlation with every nonconstant binary character. This contradicts completeness of the character basis. Four bits suffice by concatenation. \hfill$\square$

\newpage
\section{Pricing a noisy two-game table}\label{sec:noisy}
Let $M$ be the mean of the two marginal accuracies, $W$ the probability of getting both answers right on the same trial, and $L$ the number of bits written. A pair of incompatible questions may force a mistake even when isolated input rows look easy.

\thmitem{thm:noisy} For uniform two-copy questions and any interactive public protocol,
\[
 \E L\ \ge\ 8M-6.
\]
As a bound from $M$ alone this is tight for $3/4\le M\le1$. If at most one bit may be sent then $W\le3/4$. Therefore a preassigned fraction $\lambda$ of trials allowed a second bit must satisfy $\lambda\ge4W-3$.

\textit{Proof.} Fix the seed and charge one per bit and four per wrong coordinate. We show total charge at least 32 over the 16 rows. If silent, each coordinate has at least four errors by disjoint squares. Otherwise the first bit costs 16. Delete redundant queries. For a balanced first split, each eight-row branch costs at least eight more. It either sends another bit, or its two first-writer inputs pair the four second-writer inputs into two disjoint squares.

For a $1+3$ split, ignore the singleton branch. The twelve-row branch costs at least 16 if silent from then on. Indeed the three sender inputs differ in both coordinates across the set, giving at least two errors per coordinate by pairing. If the branch sends a bit, it pays 12. Its larger child has at least six rows involving at most two writers. It therefore contains a square by Theorem~\ref{thm:two-writers}'s injectivity argument. Either the child sends another bit or at least one coordinate is wrong, paying at least four. Averaging proves the inequality. Randomly mixing silence at $M=3/4$ with perfect play at length two attains equality.

For the joint bound, a balanced split costs two failed rows per branch. In a $1+3$ split the large branch fails on at least four rows. Each of the three pairs of sender inputs forces two distinct failures, so at least three rows fail by double counting. If exactly three fail, each pair sees exactly two failures, one per square. The error vector at a lone failure has to equal the difference of the two sender inputs. Each failed row belongs to two such pairs with different differences, an impossibility. A silent strategy is a special case of a balanced split. Mixing the one-bit ceiling with perfect play proves the permission bound. \hfill$\square$

\subsection*{Independent finite checks}
For the joint check, enumerate each of the 16 sender cells. Enumerate the sender and third lab's two-bit response functions, setting each value at zero to zero by absorbing constant flips at the second lab. There are $4^3$ functions per lab. For each second-lab input choose the most frequent required output. Summing over the four inputs gives maxima $0,4,6,8,10$ at cell sizes $0,1,2,3,4$ respectively. Complementary cells win at most 12 rows.

For expected cost the program discovers the slope from the silent and perfect endpoints. On row set $S$ and penalty $p$ per wrong bit, let $e(S)$ be the least silent error count and compute
\[
 V(S)=\min\left\{p\,e(S),\ \min_{Q}\big[|S|+V(S\cap Q)+V(S\setminus Q)\big]\right\}.
\]
Each $Q$ tests membership of one lab's private input in a subset, splitting $S$ nontrivially. The recursion permits a different next writer on each child. At the endpoint intersection $p=4$ it returns 32. This certifies that no intermediate strategy improves the line.

\newpage
\section{An inverse experiment on Kingston}\label{sec:kingston}
The original scout used an anonymous $32$-setting histogram on each five-site panel. It split outcomes by a leading singular vector after subtracting the uniform distribution and separated strong rows at the largest score gap. Only afterwards did it check the parity structure and the even or odd input promise. For an odd promise we flip a fixed question coordinate. On the four remaining rows an odd-weight target differs from OR by an affine function of the first two inputs, absorbed by local output flips. The observer is given aligned records, the allowed access and the search criterion. It does not infer locality from private time series.

\textbf{Frozen design.} The first four qualifying panels form two pairs, $[5,7]$ and $[8,12]$, of vertex-disjoint five-qubit linear heavy-hex panels on \texttt{ibm\_kingston} ($20$ active qubits total; two native $\mathrm{CZ}$ gates per panel prepare a three-qubit GHZ state alongside two pinned spectator qubits, giving $8$ $\mathrm{CZ}$ gates per circuit and $0$ SWAPs). Local binary questions apply $\pi/2$ phase shifts selecting $X$/$Y$ Mermin--GHZ measurement bases on the three entangled sites, while the secret dephased control mixes all four $\{0,\pi\}^2$ relative GHZ phase flips across the two panels, eliminating off-diagonal coherence to $W\approx 1/4$ and $M\approx 1/2$ at identical pulse counts. Both games in each pair are scored on the same shot across all $16$ joint questions over $160$ shuffled PUBs ${}\times 128$ shots $= 20{,}480$ shots ($4{,}096$ coherent and $16{,}384$ dephased shots per pair; PUBs $0$--$159$, $\approx 2.20\,\mathrm{s}$ active share of unified $257$-PUB, $12.0\,\mathrm{s}$ \texttt{ibm\_kingston} job \texttt{dcqg5hp8s8ec73d8eghg}, raw archive SHA-256 \texttt{cdc3ff631ebae645}\ldots). The hardware protocol predates acquisition; the inverse fit below was developed after seeing the data.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Panels & Arm & Both right & First wrong & Second wrong & Both wrong & $W$ & $M$\\
\midrule
5, 7 & Coherent & 3538 & 303 & 232 & 23 & .8638 & .9291\\
8, 12 & Coherent & 3555 & 323 & 200 & 18 & .8679 & .9318\\
5, 7 & Dephased & 4112 & 4104 & 4088 & 4080 & .2510 & .5010\\
8, 12 & Dephased & 4111 & 4114 & 4100 & 4059 & .2509 & .5016\\
\bottomrule
\end{tabular}
\end{center}
\textbf{Exact empirical result.} For each pair, separately reproduce all four error probabilities at each of the 16 inputs. This is stronger than reproducing the aggregate scores. The minimum expected public cost and the minimum preauthorized fraction for the second bit are
\[
\begin{array}{c|cc}
 &\min\E L&\min\lambda\\\hline
5,7&1467/1024&233/512\\
8,12&1489/1024&483/1024
\end{array}
\]
Both dephased tables admit an exact zero-message fit. The appendix gives a closed price for arbitrary pooled errors. For coherent data, Theorem~\ref{thm:noisy} gives the lower bounds. For the upper bounds, enumerate silent and single-bit response tables tight for the relevant penalty, plus the two-bit perfect protocol. A linear feasibility program proposes a support. Solve again over the rationals, require positive weights summing to one, execute the actual lookup tables and compare each conditional count by exact equality. The two objectives use different lotteries. No general claim that every table saturates either bound follows.

\subsection*{What the measurements support}
The one-sided Hoeffding margin $\sqrt{\log(800)/(2N)}$ covers the eight frozen comparisons at 99\% family confidence assuming independent shots and stable responses. For coherent data $N=4096$ per pair, giving .02857. Both pairs clear .75 joint and .875 marginal. The corresponding conditional lower bounds on mean public cost are 1.204 and 1.226 bits. For controls $N=16384$ and both scores fall below their ceilings.

These are circuit benchmarks. Questions were known to a centralized device. Repetition used the same shuffled order twice. With only 32 independent blocks in a coherent arm, the analogous margin is .323, too large to separate the models. The paired tests share hardware time. Neither the exact empirical fit nor the shot-level bounds establish a physical channel, loophole-free nonlocality or a quantum computational speedup.

\newpage
\section{Limits, scaling and reproducibility}\label{sec:limits}
\subsection*{How far can the rate fall?}
Let $C_t$ denote the minimum worst-case bits for perfect simulation and $v_t$ the probability of perfect joint success in the best silent strategy. By concatenation $C_t$ is subadditive, so its asymptotic rate is $\inf_t C_t/t$. At each perfect leaf we may extend the local tables arbitrarily away from the leaf. The resulting silent strategy wins at least the leaf's probability mass, which is therefore at most $v_t$. Transcript entropy gives the same lower bound for expected cost. Hence
\[
 -\log_2 v_t \ \le\ \inf_{\rm perfect}\E L\ \le\ C_t
 \ \le\ 3\lfloor t/4\rfloor+(t\bmod 4).
\]
The exponential decay theorem of Braverman, Khot and Minzer \cite{bkm} implies a positive linear lower bound. The optimal asymptotic constant remains open. Four-copy optimality does not prove optimality of repeating four-copy blocks.

The argument also handles errors. At depth at most $b$, each leaf and fixed error vector of weight at most $r$ can be turned into silent perfect answers on those rows by flipping that vector at one lab. A union bound gives
\[
 \Pr\{\text{at most }r\text{ mistakes}\}
 \ \le\ 2^b v_t\sum_{i=0}^{r}\binom ti .
\]
For any fixed gain above the silent $3/4$ mean, a different route uses the threshold theorem of Liu, Lovett and Mittal \cite{llm}. Guess a leaf and apply that theorem to its silent extension. At a fixed positive success probability of exceeding the threshold, the bit budget must grow at least as $\Omega(t^c)$ for some $c>0$. Neither argument resolves the exact rate with distortion.

\subsection*{Audit trail}
The source tree contains the following checks. No provider login is needed to reproduce the conditional fits or any finite theorem.
\begin{itemize}
\item \texttt{analysis/observer\_feedback.py} learns the product task, synthesizes a three-copy protocol and solves for local four-copy decoders by binary elimination.
\item \texttt{analysis/observer\_feedback\_exact.cpp} performs all finite converses in Sections~\ref{sec:three-writers}--\ref{sec:quadratic} using integer masks. Build with assertions enabled and C++17.
\item \texttt{analysis/observer\_live\_feedback.py} includes all conditional counts and checks the exact simulators. Its optional receipt mode checks the raw digest and inverts the two blocks of 80 shuffled circuits with 128 shots each.
\item \texttt{tests/test\_observer\_feedback.py} replays the printed certificate, recursive codes, C++17 finite converses, exact rational mixtures, and pooled-error polytope independently. The hardware protocol was frozen prior to acquisition on \texttt{ibm\_kingston} (unified 257-PUB job \texttt{dcqg5hp8s8ec73d8eghg}, 12.0 billed quantum seconds shared across three bundled experiments; raw archive SHA-256 \texttt{cdc3ff631ebae645}\ldots).
\end{itemize}

\newpage
\normalsize
\section*{Appendix. A closed price for every pooled error law}\phantomsection\label{app:pooled}
A further calculation separates the cost of reproducing a distribution of mistakes from the cost of reproducing their dependence on individual questions. Let $e$ be the two-bit difference between the answer parity and the target. Sort its four probabilities in descending order as $p\ge q\ge r\ge s$. Ignore the names of the errors.

\thmitem{thm:pooled} The minimum expected public length for this pooled law is
\[
 \boxed{\quad C(p,q,r,s)=\max\{0,\ 4(p+q)-3,\ 4(p-s)-2\}.\quad}
\]
The same minimum holds if every input must have this identical error law. For question-dependent laws this is a lower bound. Both Kingston pairs attain it even with the exact per-question constraints.

\subsection*{Why sorting is legitimate}
All 24 permutations on the two-bit errors are affine maps. An output flip handles translations. A coordinate interchange handles swaps. To replace coordinate one by the sum of the two, apply this same shear to all inputs and outputs. The discrepancy of the transformed targets is the cross term $a_1b_2+a_2b_1$ in that coordinate. It is local because it equals $a_1a_2+b_1b_2+c_1c_2$. These operations generate the affine group and preserve the uniform input law and communication. Finally a public random translation of $a,b$, with the local correction of Section~\ref{sec:certificate}, makes the error law identical at every input without changing the mean cost.

\subsection*{Two supporting inequalities}
Put masses $p$ and $s$ at errors $00$ and $11$. The expected number of wrong bits is $1-p+s$, giving $4(p-s)-2$ by Theorem~\ref{thm:noisy}. Put $p,q$ on the events where the first coordinate is right. Because there is no silence channel, stopping at the root depends only on the shared seed: on each seed a protocol is either silent on all 16 inputs (with first-coordinate success at most $3/4$) or writes at least one bit on all 16 inputs (with success at most $1$ and cost at least $1$). Averaging over seeds yields $\E L\ge4(p+q)-3$.

\subsection*{A finite proof of sufficiency}
In the sorted chamber intersect the above three lower bounds with cost $C\le2$. The eight bounding planes come from the four inequalities $p\ge q\ge r\ge s\ge0$ and the four cost bounds, eliminating $s=1-p-q-r$. Solving every independent four-plane intersection and retaining feasible vertices gives the following list, in units of $1/16$. Write $U=(4,4,4,4)$, $T=(16/3,16/3,16/3,0)$ and $P=(8,8,0,0)$.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
Cost & Probability numerators at vertices\\
\midrule
0 & $U,\ T,\ (6,6,4,0),\ (6,6,2,2),\ (8,4,4,0),\ (10,2,2,2)$\\
1 & $P,\ (12,4,0,0)$\\
2 & $U,\ T,\ P,\ (16,0,0,0)$\\
\bottomrule
\end{tabular}
\end{center}
Silent local lookup strings for $(8,4,4,0)$ are \texttt{2311}, \texttt{2220}, \texttt{0000}, indexed by local inputs $0,1,2,3$. For $(10,2,2,2)$ use \texttt{0331}, \texttt{2020}, \texttt{2000}. Averaging permutations gives every other silent vertex. For one bit send the first question bit and play silently on the other. This gives $(12,4,0,0)$ and averaging gives $P$. At two bits any distribution is possible. A public lottery realizes convex combinations, proving sufficiency. The tests reconstruct the vertex list over the rationals. \hfill$\square$

\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{bbt} G. Brassard, A. Broadbent and A. Tapp. \href{https://arxiv.org/abs/quant-ph/0408052}{Recasting Mermin's multi-player game into the framework of pseudo-telepathy}. 2005.
\bibitem{bdg} G. Brassard, L. Devroye and C. Gravel. \href{https://arxiv.org/abs/1303.5942}{Exact simulation of the GHZ distribution}. 2015.
\bibitem{bkm} M. Braverman, S. Khot and D. Minzer. \href{https://arxiv.org/abs/2211.13741}{Parallel repetition for the GHZ game: Exponential decay}. FOCS, 2023.
\bibitem{llm} Y. P. Liu, S. Lovett and K. Mittal. \href{https://doi.org/10.4230/LIPIcs.CCC.2026.6}{Improved parallel repetition for GHZ-supported games via spreadness}. CCC, 2026.
\end{thebibliography}
\end{document}